\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Optimal bias for random walk on high-density dynamical percolation},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\Var}{Var}

\title{Optimal bias for random walk on high-density dynamical percolation}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the dependence of the speed of a biased random walk on
the bias for dynamical bond percolation on \(\Z^d\), \(d\ge 2\), in a
joint limit of high density and slow refresh. Set \(p=1-\eps^2\) and
let each bond refresh at rate \(\mu=c\sqrt{p(1-p)}\), with \(c>0\)
fixed. For all sufficiently small \(\eps\), the speed is strictly
increasing on the entire nonnegative bias axis if \(c\ge 1\). If
\(0<c<1\), it increases strictly up to a unique maximum and then
decreases strictly. The maximizing bias is
\(\log((2d-2)/((1-c)\eps))+o(1)\), and the maximal speed is
\(1-(2-c)\eps+o(\eps)\). The proof identifies the limiting rescaled
speed loss as \(y+1/(c+y)\), where \(y=(2d-2)e^{-\lambda}/\eps\).
Uniform control of two derivatives up to \(y=0\) resolves the critical
case \(c=1\), where the first derivative vanishes at the endpoint.
\end{abstract}

\section{Introduction}

A walker facing a closed bond can wait for the bond to open or move
sideways and try to advance along a different line. Increasing the bias
in the direction of travel makes the walker more likely to advance when
the way is open. It also makes a sideways move less likely.
We determine how these two effects balance when closed bonds are rare
and their mean lifetime diverges.

\subsection{Model and main result}
Let \(e_1,\ldots,e_d\) be the coordinate vectors in \(\Z^d\), where
\(d\ge 2\), and set \(k=2d-2\). Each unoriented nearest-neighbor bond
is initially open with probability \(p\) and closed with probability
\(q=1-p\), independently of the other bonds. At the times of a
rate-\(\mu\) Poisson process the bond replaces its state by a fresh
Bernoulli\((p)\) variable, with \(1\) denoting open. The clocks and
new states are independent across bonds and independent of the initial
configuration.

A walker starts at the origin and attempts a step at each ring of an
independent rate-one Poisson clock. Given a bias \(\lambda\ge 0\), it
chooses \(e_1\) with weight \(e^\lambda\), \(-e_1\) with weight
\(e^{-\lambda}\), and each of the \(k\) transverse directions
\(\pm e_j\), \(2\le j\le d\), with weight \(1\). These choices are
independent of one another, the clocks and the environment. The walker
crosses the chosen bond if it is open and stays put otherwise. Write
\(X_t\) for its position at time \(t\). We use the joint law of the
environment and the walk.

\begin{theorem}\label{thm:main}
Fix \(d\ge 2\) and \(c>0\), and put
\begin{equation}\label{eq:regime}
  q=1-p=\eps^2,\qquad \mu=c\sqrt{pq}.
\end{equation}
There exists \(\eps_0=\eps_0(c,d)>0\) such that, for
\(0<\eps<\eps_0\) and each \(\lambda\ge 0\), the limit
\[
  v(\lambda)=\lim_{t\to\infty}\frac{X_t\cdot e_1}{t}
\]
exists almost surely and is deterministic. Its dependence on the bias
is as follows.
\begin{enumerate}
\item If \(c\ge 1\), then \(v\) is strictly increasing on \([0,\infty)\).
\item If \(0<c<1\), then \(v\) has a unique maximizer \(\lambda_*\).
It is strictly increasing on \([0,\lambda_*]\) and strictly decreasing
on \([\lambda_*,\infty)\). As \(\eps\downarrow 0\),
\begin{equation}\label{eq:optimum}
  \lambda_*=\log\frac{k}{(1-c)\eps}+o(1),
  \qquad
  v(\lambda_*)=1-(2-c)\eps+o(\eps).
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{Relation to earlier results}
For fixed \(p\in(0,1)\) and \(\mu>0\), Andres, Gantert, Schmid and
Sousi \cite[Theorem~1.2]{AGSS} established the law of large numbers and
continuous differentiability of the speed at positive bias. In dimension
\(d\ge 2\) they proved that, for all sufficiently large biases, the
speed is strictly increasing if \(\mu^2>pq\) and strictly decreasing
if \(\mu^2<pq\) \cite[Theorem~1.3]{AGSS}. On the critical curve
\(\mu^2=pq\), Olzhabayev and Schmid \cite[Theorems~1.3 and~1.4]{OS}
obtained a second-order expansion in \(e^{-\lambda}\) and proved
eventual strict increase. Couillard \cite[Theorem~33]{Couillard}
gave a criterion for eventual monotonicity of the speed of the
normalized walk among dynamical random conductances.

The expansion in \cite[Proposition~4.1]{AGSS} has a bias threshold
and an error constant depending on \(\mu\) and \(d\). On the critical
curve the corresponding bounds in \cite[Theorem~1.3]{OS} depend on
\(p\) and \(d\). In another direction, \cite[Proposition~5.2]{AGSS}
gives strict increase at every positive bias for
\(p>\widetilde p(\mu)\) with \(\mu\) fixed. This last result gives
no estimate ensuring that \(1-\eps^2>\widetilde p(c\sqrt{pq})\) as
\(\eps\downarrow 0\). Thus the behavior over the full range of biases
in the joint limit requires uniform estimates.

Theorem~\ref{thm:main} treats all biases on each of the curves
\eqref{eq:regime} near \(p=1\). For \(c>1\) it rules out, on this
part of the curve, the nonmonotonicity asked about in
\cite[Question~1.7]{AGSS}. For \(c<1\) it locates the change of
monotonicity and shows that it occurs only once.

\subsection{The scale of the maximum}
Set \(x=e^{-\lambda}\) and denote the speed in this coordinate by \(V(x)\).
At \(x=0\) we allow only forward attempts. With \(D(x)=1+kx+x^2\),
the forward, backward and individual transverse probabilities are
\[
  a(x)=\frac{1}{D(x)},\qquad b(x)=\frac{x^2}{D(x)},\qquad
  \tau(x)=\frac{x}{D(x)}.
\]
Write \(\pi_x\) for this probability law and
\(g(x)=a(x)-b(x)\) for the speed when every bond is open.

For small \(x\), the cost \(1-g(x)\) of attempts in other directions
is asymptotic to \(kx\). A newly encountered forward bond is closed
with probability \(\eps^2\). While the walker is blocked, the rate
of refresh is \(\mu\) and the rate of transverse attempts is
\(k\tau(x)\). This suggests a further loss of order
\(\eps^2/(\mu+kx)\). Both losses are of order \(\eps\) when
\(kx\) is of order \(\eps\). Accordingly, put
\begin{equation}\label{eq:scale}
  L=\log(1/\eps),\qquad
  F_\eps(y)=\frac{1-V(\eps y/k)}{\eps},\qquad
  f_c(y)=y+\frac{1}{c+y}.
\end{equation}
Here \(0\le y\le k/\eps\) for \(F_\eps\). The following estimates
justify the preceding calculation and control the number of extrema.

\begin{proposition}\label{prop:estimates}
Under \eqref{eq:regime}, for all sufficiently small \(\eps\) the
almost sure speed exists for each \(x\in[0,1]\), is deterministic and
satisfies \(V\in C^2[0,1]\), with one-sided derivatives at the endpoints.
As \(\eps\downarrow 0\),
\begin{align}
  \max_{0\le j\le 2}\ \sup_{0\le y\le L^{12}}
    \bigl|F_\eps^{(j)}(y)-f_c^{(j)}(y)\bigr| &=o(1),
       \label{eq:inner}\\
  \sup_{\eps L^{12}/k\le x\le 1}|V'(x)-g'(x)| &=o(1).
       \label{eq:outer}
\end{align}
At infinite bias we have the exact identities
\begin{equation}\label{eq:edge}
  V(0)=\frac{p\mu}{\mu+q},\qquad
  V'(0)=\frac{kp(pq-\mu^2)}{(\mu+q)^2}.
\end{equation}
\end{proposition}

The identities \eqref{eq:edge} are the first two coefficients in
\cite[Proposition~4.1]{AGSS}, since the reciprocal of the normalizing
constant there is \(x/D(x)=x+O(x^2)\). We derive them directly below.
The exact cancellation in \(V'(0)\) at \(c=1\) is important because
the error in \eqref{eq:inner} can exceed \(f_1'(y)\) near zero.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:estimates}]
The fully open walk satisfies
\[
  g'(x)=-\frac{k+4x+kx^2}{D(x)^2}
       \le -\frac{k}{(k+2)^2},\qquad 0\le x\le 1.
\]
Thus \eqref{eq:outer} gives \(V'<0\) on \([\eps L^{12}/k,1]\).
For smaller \(x\) we use
\[
  F_\eps'(y)=-\frac{1}{k}V'(\eps y/k),\qquad
  f_c'(y)=1-\frac{1}{(c+y)^2},\qquad
  f_c''(y)=\frac{2}{(c+y)^3}.
\]
On \([2,L^{12}]\) we have \(f_c'\ge 3/4\), so \(F_\eps'>0\)
there by \eqref{eq:inner}. On \([0,2]\) we have
\(f_c''\ge 2/(c+2)^3\), so \(F_\eps'\) is strictly increasing there.
By \eqref{eq:edge},
\[
  F_\eps'(0)=\frac{p(\mu^2-pq)}{(\mu+q)^2}.
\]
For \(c\ge 1\) this value is nonnegative. It follows that
\(V'(x)<0\) for every \(0<x\le 1\), including in the critical case.
Since \(x=e^{-\lambda}\) decreases strictly, \(v\) increases strictly.

If \(0<c<1\), the initial derivative is negative. Hence \(F_\eps'\)
has a unique zero \(y_\eps\) in \((0,2)\), is negative to its left
and is positive to its right up to \(L^{12}\). With
\(x_*=\eps y_\eps/k\), this gives \(V'>0\) on \((0,x_*)\) and
\(V'<0\) on \((x_*,1]\). The asserted monotonicity follows with
\(\lambda_*=-\log x_*\). By \eqref{eq:inner} any subsequential limit
of \(y_\eps\) solves \(f_c'(y)=0\) on \([0,2]\), so \(y_\eps\to 1-c\).
Consequently
\[
 \lambda_*=\log\frac{k}{\eps y_\eps}
           =\log\frac{k}{(1-c)\eps}+o(1),\qquad
 F_\eps(y_\eps)\longrightarrow f_c(1-c)=2-c.
\]
This proves \eqref{eq:optimum}.
\end{proof}

The rest of the paper proves Proposition~\ref{prop:estimates}.
Section~\ref{sec:history} replaces the past by a finite sequence of
attempts, with an error bound conditional on every direction sequence.
This permits differentiation even when some direction probabilities
vanish. Section~\ref{sec:outer} proves \eqref{eq:outer} by differentiating
the direction law. Section~\ref{sec:inner} isolates the effect of one
closed bond and uses Cauchy's estimates to obtain \eqref{eq:inner}.
Section~\ref{sec:endpoint} computes \eqref{eq:edge}. Throughout,
constants denoted by \(C\) may change from line to line and depend
only on \(c,d\). We take \(\eps\) small enough that \(L>1\),
\(\eps L^{12}<k\) and \(0<\mu\le 1\).

\section{Exploration and truncation of the history}\label{sec:history}

\subsection{The record of queried bonds}
We construct the walk at its attempt times. At index \(i\ge 1\) take
independent inputs consisting of a mean-one exponential waiting time
\(S_i\), a field \((U_{i,e})_e\) of independent uniform variables on
\([0,1]\) indexed by bonds, a Bernoulli\((p)\) variable \(B_i\), and a
direction \(A_i\) of law \(\pi_x\). The inputs at distinct indices are
independent. We call \(B_i\) the proposed state. Use \(\Prob_x\) and
\(\E_x\) for probability and expectation under this construction.

Maintain a finite record of bonds and their states in coordinates
relative to the walker. Start with the empty record. Before attempt
\(i\), retain a recorded bond \(e\) precisely when
\(U_{i,e}\le e^{-\mu S_i}\), deleting all other entries. Query the
bond \(\{0,A_i\}\). If it is recorded, use its state and ignore
\(B_i\). Otherwise insert it with state \(B_i\) and use that state.
Make the move if the state is open and translate the entire record by
the negative of the actual displacement. Let \(Z_i\in\{-1,0,1\}\) be
the longitudinal component of this displacement.

To check the construction, condition on the past and on \(S_i\). The
indicators of no refresh during this interval for the recorded bonds
are independent with common probability \(e^{-\mu S_i}\). Immediately
before the query, the unrecorded bonds have conditionally independent
equilibrium states given the explored information. Indeed, this holds
initially, and deletion preserves the property because the last mark
on a refreshed bond is independent of the refresh times and of all
other marks. A query reveals at most one previously unknown state,
and the resulting translation is determined by the revealed
information. This proves the property by induction and gives the
required walk law. In particular, a zero proposal can go unused,
whereas a run from an empty record with all proposals equal to one
executes every move.

Write
\begin{equation}\label{eq:r}
  r=\E_x e^{-\mu S_i}=\frac{1}{1+\mu}.
\end{equation}
An entry, conditional on the history through its insertion, survives
the next \(h\) deletion steps with probability \(r^h\). This holds
even if all directions and proposals are fixed in advance. At each
step the relative position of the entry before deletion is determined
by the past, and the next waiting time and uniform field are independent
of that past. Repeated queries of a retained entry leave its insertion
time unchanged.

\subsection{Coupling two histories}
Set
\[
  N=\left\lceil \eps^{-1} L^3\right\rceil .
\]
This choice makes \(\mu N\) large enough for old records to disappear
while \(Nq\to 0\). The next estimate holds for every prescribed sequence
of directions, including sequences of zero probability at \(x=0\).

\begin{lemma}\label{lem:coupling}
Let \(n\ge N\) and \(n\le m\le 4n^2\) be integers. Compare a run of
length \(m\) starting empty with a run starting empty on its last
\(n\) inputs. Use identical inputs in relative coordinates on the
common indices. For every fixed string of \(m\) directions, the
probability that the last longitudinal displacements differ is at
most \(n^{-30}\).
\end{lemma}

\begin{proof}
Put \(H=\lceil 80\log n/\mu\rceil\). By \eqref{eq:r} and the insertion
bound, the probability that some entry in either run survives \(H\)
further deletion steps within its run is at most
\begin{equation}\label{eq:lifetime}
  (m+n)r^H\le 5n^2 n^{-40},
\end{equation}
where we used \(\log(1+\mu)\ge\mu/2\). Partition the common part into
\(\lfloor n/(2H)\rfloor\) disjoint blocks of length \(2H\), ignoring
the remainder. Call a block good if every proposal in it equals one.

Suppose the event bounded in \eqref{eq:lifetime} does not occur.
By the midpoint of a good block, every entry present before the
block has expired in both runs. All remaining entries are open.
Throughout the second half of the block both runs therefore execute
every move. Their translations agree, and matching relative bonds use
the same deletion indicators. A query leaves an open entry at the
queried bond in both runs, regardless of earlier presence. Thus any
discrepancy at the end must come from an entry present at the midpoint
in just one run that has since undergone neither deletion nor query.
Such an entry would have survived \(H\) deletion steps. It follows
that the records agree by the end of the block. The last moves of the
block also agree, and all subsequent displacements coincide.

For fixed directions the good-block events are independent, each of
probability
\[
  p^{2H}\ge \exp(-4qH)\ge e^{-4q}n^{-\delta},
  \qquad \delta=\frac{320q}{\mu}.
\]
Uniformly for \(n\ge N\) we have \(H\le 81\log n/\mu\) and \(n\ge 4H\)
for small \(\eps\), since \(\mu N/\log N\to\infty\) and \(n/\log n\)
is increasing on this range. Using
\(\lfloor n/(2H)\rfloor\ge n/(4H)\) and \(e^{-4q}\ge 1/2\), we bound
the probability of no good block by
\[
  \exp\left(-\frac{\mu n^{1-\delta}}{648\log n}\right).
\]
For small \(\eps\), \(\delta<1/2\) and
\(n^{1-\delta}/(\log n)^2\) is increasing for \(n\ge N\). Moreover,
\[
  \frac{\mu N^{1-\delta}}{(\log N)^2}\sim cL,
\]
because \(\delta\log N=o(1)\). Hence the last probability bound is at
most \(n^{-40}\) for all \(n\ge N\) once \(\eps\) is small enough.
Adding \eqref{eq:lifetime} gives the claim.
\end{proof}

\subsection{Differentiation and the law of large numbers}

\begin{lemma}\label{lem:trunc}
Let \(u_m(x)=\E_x Z_m\) for a run of length \(m\) starting empty.
For each \(x\in[0,1]\) the almost sure speed exists and equals
\(V(x)=\lim_{m\to\infty}u_m(x)\). Moreover, \(V\in C^2[0,1]\) and
for \(j=0,1,2\) and \(n\ge N\),
\begin{equation}\label{eq:trunc}
  \sup_{0\le x\le 1}\bigl|V^{(j)}(x)-u_n^{(j)}(x)\bigr|
      \le C n^{j-30}.
\end{equation}
\end{lemma}

\begin{proof}
The first two derivatives of the vector \(\pi_x\) have bounded
\(\ell^1\) norms on \([0,1]\). The product rule yields
\[
  \bigl\|\partial_x^j\pi_x^{\otimes m}\bigr\|_1\le C m^j,
  \qquad 0\le j\le 2.
\]
Indeed, each undifferentiated factor has norm one and the two
derivatives can act on the same factor or on an ordered pair of
distinct factors. For a prescribed string of directions, the mean
difference of the last displacements in Lemma~\ref{lem:coupling}
is independent of \(x\) and has modulus at most \(2n^{-30}\).
Integrating this difference against the product law and differentiating
the finite sum gives
\[
  \sup_{0\le x\le 1}
  \bigl|u_m^{(j)}(x)-u_n^{(j)}(x)\bigr|\le C n^{j-30},
  \qquad n\le m\le 2n.
\]
Sum this estimate over successive doublings from \(n\), followed by
a final interval of ratio at most two. The geometric sum gives the
same bound, with a different constant, for all \(m\ge n\). Thus the
functions and their first two derivatives converge uniformly. Passing
to the limit in the fundamental theorem of calculus identifies the
derivatives of the limit and proves \eqref{eq:trunc} for that limit.

To identify the limit with the speed, fix \(x\) and put
\(s_i=\lfloor\sqrt i\rfloor\). Let \(\widehat Z_i\) be the last
displacement in a run starting empty on inputs \(i-s_i+1,\ldots,i\).
For \(s_i\ge N\), Lemma~\ref{lem:coupling} applies since
\(i\le 4s_i^2\). As \(\sum_i s_i^{-30}<\infty\), almost surely
\(Z_i=\widehat Z_i\) for all but finitely many \(i\).
For indices at most \(M\), two truncated variables separated by more
than \(\sqrt M\) depend on disjoint inputs. Counting the remaining
pairs and using boundedness gives
\[
  \Var_x\left(\sum_{i=1}^M\widehat Z_i\right)\le C M^{3/2}.
\]
Chebyshev's inequality and the Borel--Cantelli lemma give almost sure
convergence of the centered averages to zero along \(M=\ell^4\).
The centered summands are bounded by two and
\(((\ell+1)^4-\ell^4)/\ell^4\to 0\), so convergence holds along all
integers. The averages of the means \(u_{s_i}(x)\) converge to the
limit of \(u_m(x)\). This proves the asserted limit per attempt.
The number of attempts through time \(t\), divided by \(t\), tends
to one almost surely by the strong law for the waiting times, which
gives the same limit per unit time.
\end{proof}

\section{Comparison with the fully open walk}\label{sec:outer}

In this section and the next take \(n=N\). Let \(W_n=A_n\cdot e_1\)
be the longitudinal displacement of the attempted step and write
\[
  R_n(x)=g(x)-u_n(x)=\E_x(W_n-Z_n).
\]
For a prescribed direction string \(A=(A_1,\ldots,A_n)\), let
\(\Delta_n(A)\) be the expectation of \(W_n-Z_n\) over all other
inputs. The difference has modulus at most one and vanishes when all
proposals equal one. Thus
\begin{equation}\label{eq:delta}
  |\Delta_n(A)|\le 1-p^n\le nq
\end{equation}
for every \(A\).

For \(x>0\), the logarithmic derivative of the direction law gives
a sharper bound than direct differentiation in \(\ell^1\).
Let \(J(u)=1-u\cdot e_1\) for any direction \(u\). Since
\(\pi_x(u)=x^{J(u)}/D(x)\) and \(\E_x J(A_1)=xD'(x)/D(x)\),
\[
  \ell_x(u):=\partial_x\log\pi_x(u)
      =\frac{J(u)-\E_x J(A_1)}{x}.
\]
In particular \(\ell_x(A_1)\) is centered and, for \(0<x\le 1\),
\[
  \E_x \ell_x(A_1)^2\le
  \frac{kx+4x^2}{D(x)x^2}\le\frac{k+4}{x}.
\]
Only the direction weights in \(\E_x\Delta_n(A)\) depend on \(x\).
Differentiating and applying \eqref{eq:delta}, Cauchy--Schwarz and
independence, we obtain
\begin{align*}
  R_n'(x)&=\E_x\left[\Delta_n(A)\sum_{i=1}^n\ell_x(A_i)\right],\\
  |R_n'(x)|&\le nq\sqrt{\frac{n(k+4)}{x}}.
\end{align*}
For \(x\ge\eps L^{12}/k\) the last bound is \(O(L^{-3/2})\), since
\(n=O(\eps^{-1}L^3)\) and \(q=\eps^2\). Together with
\eqref{eq:trunc} this proves \eqref{eq:outer}.

\section{The contribution of a single closed proposal}\label{sec:inner}

On the scale \(x=\eps y/k\) of \eqref{eq:scale}, the leading contribution to \(R_n\)
comes from a closed forward bond that the walker keeps trying to
cross. To estimate the derivatives of the error, extend the finite
sum to complex \(z\) by setting
\[
  R_n(z)=\sum_A \Delta_n(A)\prod_{i=1}^n\pi_z(A_i),
  \qquad \pi_z(u)=\frac{z^{J(u)}}{D(z)}.
\]
We take \(z^0=1\) also at zero. This extension changes only the
direction weights. Define
\begin{equation}\label{eq:models}
  M_n(z)=q p^{n-1}\sum_{i=1}^n a(z)^{n-i+1}r^{n-i},
  \qquad M(z)=\frac{q}{D(z)-r}.
\end{equation}
The summand corresponds to a sole zero proposal at \(i\), forward
attempts from \(i\) through \(n\), and survival of the entry through
the intervening deletion steps.

\begin{lemma}\label{lem:complex}
For \(0\le y\le L^{12}\), let \(|w-y|\le L^{-3}\) and put
\(z=\eps w/k\). Uniformly on these disks,
\begin{equation}\label{eq:complex}
  |R_n(z)-M(z)|\le C\eps^2 L^{30}.
\end{equation}
Both functions of \(w\) are holomorphic in a neighborhood of each
closed disk.
\end{lemma}

\begin{proof}
\emph{Absolute weights.}
Write \(s=|z|\) and \(x_0=\eps y/k\). The absolute weight of a string
is its probability at \(s\) times \((D(s)/|D(z)|)^n\). We have
\[
  |s-x_0|\le |z-x_0|\le \eps L^{-3}/k,\qquad
  s\le C\eps L^{12}=o(1).
\]
Thus \(|D(z)|\ge 1/2\), and comparison of \(D(s)\) and \(D(z)\)
with \(D(x_0)\) gives
\begin{equation}\label{eq:weights}
  \left(\frac{D(s)}{|D(z)|}\right)^n
     \le (1+C\eps L^{-3})^n\le C .
\end{equation}
This is the reason for the choice of disk radius. The total absolute
weight of any collection of strings is at most a constant times its
probability at \(s\).

\smallskip
\noindent\emph{One zero proposal.}
The contribution to \(R_n(z)\) from at least two zero proposals has
modulus at most \(Cn^2q^2\) by a union bound over pairs and
\eqref{eq:weights}. The contribution from no zero proposals vanishes.
Suppose now that \(B_i=0\) and all other proposals equal one.
For any direction string with no backward attempt and no consecutive
pair of transverse attempts, we claim that the mean of \(W_n-Z_n\)
over the waiting times and deletion fields is
\begin{equation}\label{eq:suffix}
  \ind_{\{A_i=\cdots=A_n=e_1\}}\, r^{n-i}.
\end{equation}

If \(A_i\) is transverse, the only possible closed entry is a
transverse bond, which cannot cause a failed longitudinal attempt.
If \(A_i=e_1\), every earlier attempt succeeded and each earlier
forward move started at a strictly lower longitudinal level. Hence
the forward bond at \(i\) is unrecorded, and the zero proposal is
used. When every remaining attempt is forward, the last attempt
fails exactly when this closed entry survives all \(n-i\) subsequent
deletion steps. This gives \eqref{eq:suffix}, also for \(i=n\).

If there is a later transverse attempt, the first such attempt
succeeds because only the original forward bond can be recorded
closed. If it is the last attempt, \(W_n-Z_n=0\). Otherwise the next
attempt is forward, and its transverse coordinate differs from that
of the original closed bond. It succeeds, taking the walker strictly
above the level of the lower endpoint of that bond. With no backward
steps, no later forward attempt can encounter it. This proves
\eqref{eq:suffix} in every allowed case.

Under \(\Prob_s\) the probability of a backward attempt or a consecutive
pair of transverse attempts is bounded by
\[
  n b(s)+(n-1)\bigl(k\tau(s)\bigr)^2\le Cns^2 .
\]
On these exceptional strings the error in using \eqref{eq:suffix}
is at most two. Summing \eqref{eq:suffix} over all strings with the
complex weights gives \(a(z)^{n-i+1}r^{n-i}\), since each preceding
direction has weights summing to one. Each possible location of the
sole zero has probability \(qp^{n-1}\). With \eqref{eq:weights} this
yields
\begin{equation}\label{eq:onezero}
  |R_n(z)-M_n(z)|
     \le C\bigl(n^2q^2+n^2qs^2\bigr)
     \le C\eps^2 L^{30}.
\end{equation}

\smallskip
\noindent\emph{Summing the series.}
Since \(D(x_0)\ge 1\) and \(|D(z)-D(x_0)|\le C\eps L^{-3}\),
\[
  |ra(z)|\le \exp(-\mu/2+C\eps L^{-3})\le e^{-\mu/4},
\]
using \(\mu/\eps\to c>0\). In particular \(D(z)\) and \(D(z)-r\)
are nonzero on the closed disks, proving the holomorphy assertion.
The geometric sum in \eqref{eq:models} gives
\[
  M_n(z)=p^{n-1}M(z)\bigl(1-(ra(z))^n\bigr),
  \qquad |M(z)|\le Cq/\mu .
\]
Since \(\mu n\sim cL^3\), we conclude that
\[
  |M_n(z)-M(z)|
    \le C\frac{q}{\mu}\bigl(nq+e^{-\mu n/4}\bigr)
    \le C\eps^2 L^3 .
\]
Combining this with \eqref{eq:onezero} proves \eqref{eq:complex}.
\end{proof}

\subsection{Two derivatives of the rescaled speed}
Cauchy's estimates applied in the \(w\)-variable in
Lemma~\ref{lem:complex} give, for \(j=0,1,2\),
\begin{equation}\label{eq:cauchy}
  \sup_{0\le y\le L^{12}}
  \left|\frac{d^j}{dy^j}
  \left(\frac{R_n(\eps y/k)-M(\eps y/k)}{\eps}\right)\right|
    \le C\eps L^{30+3j}=o(1).
\end{equation}
The disks centered at zero give the same bounds there. Replacing
\(u_n\) by \(V\) in \(R_n=g-u_n\) costs at most
\(C\eps^{j-1}n^{j-30}=o(1)\) after scaling and differentiating,
by \eqref{eq:trunc}. Set \(\alpha_\eps=\mu/(\eps(1+\mu))\) and define
\begin{align}
  G_\eps(y)
   &:=\frac{1-g(\eps y/k)+M(\eps y/k)}{\eps}\notag\\
   &=\frac{y+2\eps y^2/k^2}{1+\eps y+\eps^2 y^2/k^2}
       +\frac{1}{\alpha_\eps+y+\eps y^2/k^2}.
       \label{eq:explicit}
\end{align}
The two estimates show that \(F_\eps\) and \(G_\eps\) differ by
\(o(1)\) uniformly through two derivatives on \([0,L^{12}]\).

To see the uniformity of the remaining approximation on this growing
interval, write \(P=1+\eps y+\eps^2y^2/k^2\) and
\(Q=\alpha_\eps+y+\eps y^2/k^2\). Subtracting \(f_c\) in
\eqref{eq:explicit} gives
\[
  G_\eps(y)-f_c(y)
   =\frac{\eps(2/k^2-1)y^2-\eps^2y^3/k^2}{P}
     +\frac{c-\alpha_\eps-\eps y^2/k^2}{Q(c+y)}.
\]
Since \(\alpha_\eps=c+O(\eps)\), both numerators and their first
two derivatives are bounded by \(C\eps(1+L^{36})\). The functions
\(P,Q,c+y\) are bounded below by \(\min(1,c/2)\) and have uniformly
bounded first and second derivatives. Their reciprocals therefore
have bounded derivatives through order two, including order zero.
The product rule and \eqref{eq:cauchy} now give \eqref{eq:inner}.

\section{The derivative at infinite bias}\label{sec:endpoint}

We finish the proof of Proposition~\ref{prop:estimates} by deriving
\eqref{eq:edge}. Here we fix \(\eps\) and again let the history length
\(n\) tend to infinity.

When \(x=0\) every attempt is forward. Let \(h_i\) be the probability
that attempt \(i\) succeeds. After a success the next forward bond
is fresh. After a failure the same bond is tried again, and it must
have refreshed for the next attempt to succeed. Consequently
\[
  h_1=p,\qquad h_{i+1}=p(1-r)+prh_i.
\]
Writing \(\rho=pr\) and \(h=p\mu/(\mu+q)\), we obtain
\begin{equation}\label{eq:h}
  h_i=h+(p-h)\rho^{i-1}.
\end{equation}
As \(u_i(0)=h_i\), Lemma~\ref{lem:trunc} yields \(V(0)=h\).

For \(1\le j<n\), replace the \(j\)-th forward attempt by a single
attempt in a specified transverse direction. Let \(\beta_j\) be the
probability of a successful forward attempt at \(j+1\) in this
experiment. Just before attempt \(j\), the forward bond has open
probability \(h_j\). The transverse bond is fresh and independent of
its state. With probability \(p\) the transverse move succeeds and
the next forward bond is fresh. With probability \(q\) it fails,
and the next forward attempt sees the former forward bond after
another waiting time. Thus
\begin{equation}\label{eq:beta}
  \beta_j=p^2+q\bigl(rh_j+(1-r)p\bigr)=p+qr(h_j-p).
\end{equation}
From attempt \(j+1\) on, each success again leads to a fresh forward
bond, since the path has never advanced beyond its current level.
Each failure leaves a known closed bond. The same affine recurrence
therefore propagates the difference in success probabilities, so the
change in the expected last longitudinal displacement is
\(\rho^{n-j-1}(\beta_j-h_{j+1})\). For \(j=n\) the change is
\(-h_n\), since a transverse attempt has zero longitudinal displacement.

At zero the derivative of \(\pi_x\) assigns mass \(1\) to each
transverse direction, \(0\) to the backward direction and \(-k\) to
the forward direction. Differentiating one factor of the product
law at a time gives
\[
  \frac{u_n'(0)}{k}
   =-h_n+\sum_{j=1}^{n-1}\rho^{n-j-1}(\beta_j-h_{j+1}).
\]
Reindex by \(\ell=n-j-1\). For fixed \(\ell\), the coefficient of
\(\rho^\ell\) tends to \((p-h)(1-qr)\) by \eqref{eq:h} and
\eqref{eq:beta}. Its modulus is bounded by one, and \(0<\rho<1\).
Dominated convergence and \eqref{eq:trunc} now give
\begin{align*}
  \frac{V'(0)}{k}
    &=-h+\frac{(p-h)(1-qr)}{1-pr}\\
    &=-\frac{p\mu}{\mu+q}+\frac{pq(p+\mu)}{(\mu+q)^2}
      =\frac{p(pq-\mu^2)}{(\mu+q)^2}.
\end{align*}
This proves \eqref{eq:edge} and completes the proof of
Proposition~\ref{prop:estimates}.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}